\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\title{Formalized Matching and Edge-Coloring Theory: K\H{o}nig's Theorems, Gallai's Identities, and Hall's Marriage Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{KonigMatching.lean}, namespace \texttt{KonigMatching}) of the classical duality theorems relating matchings, vertex covers, independent sets, edge covers, and proper edge colorings of finite graphs. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) for arbitrary finite simple graphs $G = (V, E)$ on $\mathrm{Fin}\,n$, weak duality $\nu(G) \le \tau(G)$ and Gallai's first identity $\alpha(G) + \tau(G) = |V|$ via complementation between vertex covers and independent sets; (ii) Gallai's second identity $\nu(G) + \rho(G) = |V|$ for every finite simple graph without isolated vertices, proved by extending a maximum matching to an edge cover for the upper bound and by a direct star-decomposition induction on minimal edge covers for the lower bound; (iii) for finite bipartite graphs $G = (U, W; E)$, a constructive alternating-chain pruning and augmentation lemma yielding the K\H{o}nig--Egerv\'ary theorem $\tau(G) = \nu(G)$ via fixed-point alternating reachability, together with its transfer to the induced simple graph on $\mathrm{Fin}\,(m+n)$; (iv) K\H{o}nig's second identity $\alpha(G) = \rho(G)$ for bipartite graphs without isolated vertices and both directions of Hall's marriage theorem as corollaries; (v) K\H{o}nig's line-coloring theorem $\chi'(G) = \Delta(G)$ for bipartite graphs, proved via induction on $|E|$ and a two-color Kempe-component swap over a fixed-point BFS closure; (vi) the decomposition of every $d$-regular bipartite graph into $d$ pairwise edge-disjoint perfect matchings (implying $|U| = |W|$ whenever $d \ge 1$); and (vii) explicit verified witnesses for $C_4 \cong K_{2,2}$ and $K_{2,3}$. All 31 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}

\noindent\textbf{MSC2020:} 05C70, 05C15.\\
\textbf{Keywords:} K\H{o}nig--Egerv\'ary theorem, Gallai identities, K\H{o}nig line-coloring theorem, Hall marriage theorem, bipartite matching, edge coloring, regular bipartite graphs, Lean~4 formalization.

\section{Introduction}
The structural duality between matchings, covers, independent sets, and edge colorings forms one of the central pillars of finite combinatorics \cite{diestel2017,lovasz2009,bondy2008}. On general finite simple graphs $G = (V, E)$, Gallai's two identities relate the four classical parameters---matching number $\nu(G)$, vertex cover number $\tau(G)$, independence number $\alpha(G)$, and (when $G$ has no isolated vertices) edge cover number $\rho(G)$---via $\alpha(G) + \tau(G) = |V|$ and $\nu(G) + \rho(G) = |V|$. On bipartite graphs, the weak duality $\nu(G) \le \tau(G)$ tightens to the K\H{o}nig--Egerv\'ary equality $\tau(G) = \nu(G)$, which in turn yields $\alpha(G) = \rho(G)$ (for graphs without isolated vertices) and Hall's marriage theorem. Moreover, every bipartite graph of maximum degree $\Delta$ admits a proper $\Delta$-edge-coloring (K\H{o}nig's line-coloring theorem, $\chi'(G) = \Delta(G)$), implying that every $d$-regular bipartite graph decomposes into $d$ edge-disjoint perfect matchings.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{KonigMatching.lean}, namespace \texttt{KonigMatching}, 2{,}934 lines, 133{,}996 bytes). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification log and \texttt{\#print axioms} audit of 31 declarations are archived in \texttt{anc/verification.log}.

\section{Finite Simple Graphs and Gallai's Identities}

Section~1 of \texttt{KonigMatching.lean} builds lightweight duplicate-free list utilities from scratch: the exhaustive enumeration \texttt{allFin n} of $\mathrm{Fin}\,n$ (\texttt{mem\_allFin}, \texttt{nodup\_allFin}, \texttt{length\_allFin}), pair enumeration \texttt{allPairs m n} (\texttt{mem\_allPairs}, \texttt{nodup\_allPairs}), injection and subset cardinality bounds (\texttt{length\_le\_of\_subset\_nodup}, \texttt{length\_eq\_of\_subset\_iff\_nodup}, \texttt{subset\_iff\_of\_length\_eq\_nodup}, \texttt{length\_le\_of\_injOn}), duplicate elimination (\texttt{dedup}, \texttt{listUnion}), a finite pigeonhole lemma (\texttt{exists\_fin\_not\_mem}), and well-ordering helpers (\texttt{exists\_min\_of\_nonempty}, \texttt{exists\_max\_of\_bounded}).

A finite simple graph $G = (\mathrm{Fin}\,n, \mathrm{adj})$ (\texttt{Graph n}) is given by a symmetric, irreflexive Boolean adjacency predicate. Undirected edges are represented canonically as ordered pairs $e = (u, v)$ with $u < v$ and $\mathrm{adj}(u, v) = \mathrm{true}$ (\texttt{isCanonEdge}, constructed via \texttt{mkCanonEdge}). We formalize:
\begin{itemize}
\item matchings $M$ (\texttt{IsMatching G M}): duplicate-free lists of canonical pairwise vertex-disjoint edges;
\item vertex covers $C$ (\texttt{IsVertexCover G C}): duplicate-free vertex lists hitting every edge;
\item independent sets $I$ (\texttt{IsIndepSet G I}): duplicate-free pairwise non-adjacent vertex lists;
\item edge covers $F$ (\texttt{IsEdgeCover G F}): duplicate-free lists of canonical edges covering every vertex;
\item the isolated-vertex-free predicate \texttt{NoIsolated G}: $\forall v,\;\exists u,\;\mathrm{adj}(v, u) = \mathrm{true}$.
\end{itemize}
Using bounded extrema, we define the four classical parameters \texttt{matchingNum} ($\nu$), \texttt{vertexCoverNum} ($\tau$), \texttt{indepNum} ($\alpha$), and \texttt{edgeCoverNum} ($\rho$, under \texttt{NoIsolated G}), together with attainment and optimality lemmas.

\begin{proposition}[Weak Duality]
For any matching $M$ and vertex cover $C$ of $G$, $|M| \le |C|$ (\texttt{matching\_le\_vertexCover}); hence $\nu(G) \le \tau(G)$ (\texttt{matchingNum\_le\_vertexCoverNum}).
\end{proposition}
\begin{proof}
Map each edge $e = (u, v) \in M$ to $u$ if $u \in C$ and to $v$ otherwise. By the cover property this map lands in $C$, and by vertex-disjointness of $M$ it is injective on $M$.
\end{proof}

Define the complement list $\mathrm{complFin}(S) = \mathrm{allFin}(n) \setminus S$, which satisfies $|S| + |\mathrm{complFin}(S)| = n$ for duplicate-free $S$ (\texttt{length\_add\_complFin}).

\begin{theorem}[Gallai's First Identity]
For every finite simple graph $G$ on $\mathrm{Fin}\,n$:
\begin{enumerate}
\item For duplicate-free $C$, $C$ is a vertex cover iff $\mathrm{complFin}(C)$ is an independent set (\texttt{isVertexCover\_iff\_compl\_isIndepSet}); dually, $I$ is an independent set iff $\mathrm{complFin}(I)$ is a vertex cover (\texttt{isIndepSet\_iff\_compl\_isVertexCover}).
\item $\alpha(G) + \tau(G) = n$ (\texttt{gallai\_first\_identity}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) is immediate from the edge-hitting definition. Applying~(1) to a maximum independent set gives $\tau(G) \le n - \alpha(G)$; applying~(1) to a minimum vertex cover gives $n - \tau(G) \le \alpha(G)$.
\end{proof}

For Gallai's second identity, call a vertex $v$ a \emph{leaf} in an edge set $F$ (\texttt{isLeafIn F v}) if exactly one edge of $F$ is incident to $v$.

\begin{lemma}[Star Decomposition of Minimal Edge Covers]
Let $U \subseteq \mathrm{Fin}\,n$ and let $F$ be a duplicate-free set of canonical edges of $G$ whose endpoints lie in $U$, covering every vertex of $U$. If every edge $e \in F$ touches at least one leaf of $F$ in $U$, then $F$ contains a matching $M \subseteq F$ satisfying $|M| + |F| = |U|$ (\texttt{matching\_of\_minimal\_edgeCover}).
\end{lemma}
\begin{proof}
By induction on $|F|$. If $F = \emptyset$, then $U = \emptyset$ and $M = \emptyset$. Otherwise pick $e_0 \in F$. Let $c$ be an endpoint of $e_0$ of degree $\ge 2$ in $F$ if one exists, or $c = e_0.1$ if both endpoints have degree~$1$. Let $S \subseteq F$ be the star of all edges incident to $c$. By hypothesis, every other endpoint of an edge in $S$ is a leaf in $F$ (hence incident only to its unique edge in $S$). Removing $S$ from $F$ and $V(S)$ (of size $|S| + 1$) from $U$ leaves a valid minimal edge cover $F' = F \setminus S$ on $U' = U \setminus V(S)$. By the inductive hypothesis there is a matching $M' \subseteq F'$ with $|M'| + |F'| = |U'|$. Adding any single edge $e_S \in S$ yields a matching $M = \{e_S\} \cup M' \subseteq F$ with
\[
|M| + |F| = (|M'| + 1) + (|F'| + |S|) = |U'| + (|S| + 1) = |U|. \qedhere
\]
\end{proof}

\begin{theorem}[Gallai's Second Identity]
For every finite simple graph $G$ on $\mathrm{Fin}\,n$ without isolated vertices,
\[
\nu(G) + \rho(G) = n \qquad (\texttt{gallai\_second\_identity}).
\]
\end{theorem}
\begin{proof}
For $\nu(G) + \rho(G) \le n$ (\texttt{matching\_add\_edgeCover\_upper}), take a maximum matching $M$ covering exactly $2|M|$ vertices, and add one incident edge for each of the $n - 2|M|$ uncovered vertices to obtain (after deduplication) an edge cover of size at most $|M| + (n - 2|M|) = n - |M|$. For $n \le \nu(G) + \rho(G)$ (\texttt{le\_matching\_add\_edgeCover}), take a minimum edge cover $F$. Every edge $e \in F$ must touch a leaf in $F$, for otherwise $F \setminus \{e\}$ would be a strictly smaller edge cover. Applying \texttt{matching\_of\_minimal\_edgeCover} with $U = \mathrm{allFin}(n)$ produces a matching $M \subseteq F$ with $|M| + |F| = n$, so $n \le \nu(G) + \rho(G)$.
\end{proof}

\section{Bipartite Graphs, K\H{o}nig--Egerv\'ary, and Hall's Theorem}

A finite bipartite graph $G = (\mathrm{Fin}\,m, \mathrm{Fin}\,n, \mathrm{adj})$ (\texttt{BipGraph m n}) carries a Boolean biadjacency predicate $\mathrm{adj} : \mathrm{Fin}\,m \to \mathrm{Fin}\,n \to \mathrm{Bool}$. Bipartite matchings (\texttt{IsBipMatching}) require distinct left and right endpoints; bipartite vertex covers $(L, R)$ (\texttt{IsBipVertexCover}) cover every edge with $u \in L \lor v \in R$ and have size $|L| + |R|$. Mapping each matching edge $(u, v)$ to $\mathrm{inl}(u)$ if $u \in L$ and $\mathrm{inr}(v)$ otherwise yields bipartite weak duality $|M| \le |L| + |R|$ (\texttt{bip\_weak\_duality}).

To prove tightness, we define alternating walks \texttt{AltWalkR G M v k} from unmatched left vertices to right vertices $v$, together with concrete last-edge-first chains \texttt{IsAltChain G M ch} and their backward (matching) edge lists \texttt{backEdges ch}.

\begin{lemma}[Chain Pruning and Berge Augmentation]
Let $M$ be a matching in a bipartite graph $G$.
\begin{enumerate}
\item Every alternating chain ending at right vertex $v$ can be pruned to a simple alternating chain (pairwise distinct left endpoints and pairwise distinct right endpoints) of no greater length ending at $v$ (\texttt{prune\_altChain}).
\item If there is an alternating walk from an unmatched left vertex to an unmatched right vertex $v$, then there exists a matching $M'$ with $|M'| = |M| + 1$ (\texttt{augment\_of\_altWalkR}).
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), we induct on an upper bound on chain length. After pruning the tail, if the head left endpoint $u$ repeats in the tail, \texttt{shorten\_altChain\_left\_dup} splices out the cycle to yield a strictly shorter chain ending at $v$ (noting that the base edge's left endpoint is unmatched and thus cannot match $u$). If the head right endpoint $v_0$ repeats in the tail, \texttt{shorten\_altChain\_right\_dup} truncates directly at the earlier occurrence of $v_0$. For~(2), given a simple chain $\mathrm{ch}$ ending at unmatched $v$, removing $\mathrm{backEdges}(\mathrm{ch})$ (of size $|\mathrm{ch}| - 1$) from $M$ and appending $\mathrm{ch}$ produces a valid matching of size $(|M| - (|\mathrm{ch}| - 1)) + |\mathrm{ch}| = |M| + 1$.
\end{proof}

We compute the alternating reachability sets from the unmatched left vertices via monotone fixed-point iteration (\texttt{reachStep}, \texttt{reachIter}), proving existence of a fixed point $(Z_L, Z_R)$ bounded by $m + n$ (\texttt{reachIter\_exists\_fixpoint}) and soundness (\texttt{reachIter\_sound}).

\begin{theorem}[K\H{o}nig--Egerv\'ary Theorem]
In every finite bipartite graph $G = (\mathrm{Fin}\,m, \mathrm{Fin}\,n, \mathrm{adj})$:
\begin{enumerate}
\item From any maximum matching $M$, setting $L = \mathrm{Fin}\,m \setminus Z_L$ and $R = Z_R$ yields a vertex cover of size $|L| + |R| = |M|$ (\texttt{konig\_cover\_from\_maxMatching}).
\item $\tau(G) = \nu(G)$ (\texttt{konig\_egervary\_thm}).
\end{enumerate}
\end{theorem}
\begin{proof}
Every vertex in $Z_R$ is matched by $M$, otherwise \texttt{reachIter\_sound} and \texttt{augment\_of\_altWalkR} contradict maximality of $M$. To see $(L, R)$ is a cover, suppose $(u, v)$ is an edge with $u \in Z_L$. If $(u, v) \notin M$, forward closure puts $v \in Z_R = R$. If $(u, v) \in M$, soundness shows $u$ was entered along a matching edge $(u, v')$ with $v' \in Z_R$, and matching uniqueness forces $v = v' \in R$. Finally, every vertex of $L$ is matched (since all unmatched left vertices lie in $Z_L$), every vertex of $R$ is matched, and backward closure prevents any matching edge from connecting $L$ to $R$. Hence mapping each vertex of $L \sqcup R$ to its unique incident matching edge is injective into $M$, giving $|L| + |R| \le |M|$. Combining with \texttt{bip\_weak\_duality} gives $|L| + |R| = |M|$ and $\tau(G) = \nu(G)$.
\end{proof}

Embedding any bipartite graph into a simple graph $G.\mathrm{toGraph}$ on $\mathrm{Fin}\,(m+n)$ preserves both $\nu$ and $\tau$ (\texttt{bip\_simple\_matchingNum\_eq}, \texttt{bip\_simple\_vertexCoverNum\_eq}), giving \texttt{bip\_konig\_simple}. Combining K\H{o}nig--Egerv\'ary with both Gallai identities yields two classical corollaries:

\begin{corollary}[K\H{o}nig's Second Identity and Hall's Marriage Theorem]
\begin{enumerate}
\item For every bipartite graph $G$ without isolated vertices in $G.\mathrm{toGraph}$, $\alpha(G.\mathrm{toGraph}) = \rho(G.\mathrm{toGraph})$ (\texttt{konig\_alpha\_eq\_rho}).
\item A bipartite graph $G$ satisfies Hall's condition ($\forall S \subseteq \mathrm{Fin}\,m,\;|S| \le |N(S)|$) if and only if $G$ admits a matching of size $m$ covering the entire left part (\texttt{hall\_marriage\_thm}).
\end{enumerate}
\end{corollary}
\begin{proof}
For~(1), $\alpha + \tau = m + n = \nu + \rho$ and $\tau = \nu$ give $\alpha = \rho$. For~(2), if $G$ satisfies Hall's condition and $(L, R)$ is a minimum vertex cover, then $S = \mathrm{Fin}\,m \setminus L$ satisfies $N(S) \subseteq R$, so $m - |L| = |S| \le |N(S)| \le |R|$ and hence $m \le |L| + |R| = \tau(G) = \nu(G) \le m$. The converse maps each $u \in S$ to its unique matched neighbor in $N(S)$.
\end{proof}

\section{K\H{o}nig's Line-Coloring Theorem}

For a bipartite graph $G = (\mathrm{Fin}\,m, \mathrm{Fin}\,n, \mathrm{adj})$, define the left degree \texttt{leftDeg G u}, right degree \texttt{rightDeg G v}, bounded degree predicate \texttt{HasMaxDegLe G d}, and exact minimum maximum degree \texttt{maxDegree G} ($\Delta(G)$). A \emph{proper $k$-edge-coloring} (\texttt{IsProperEdgeColoring G k col}) assigns a color $\mathrm{col}(u, v) \in \mathrm{Option}(\mathrm{Fin}\,k)$ such that $\mathrm{col}(u, v)$ is $\mathrm{some}$ iff $(u, v)$ is an edge, with no two edges sharing an endpoint receiving the same color.

If a left (resp.\ right) vertex has degree strictly less than $k$, the pigeonhole lemma \texttt{exists\_fin\_not\_mem} yields a color missing at that vertex (\texttt{exists\_missing\_left}, \texttt{exists\_missing\_right}).

\begin{lemma}[Two-Color Kempe Swap]
Let $\mathrm{col}$ be a proper $k$-edge-coloring of $G$. If color $c_1$ is missing at left vertex $u_0$ and color $c_2$ is missing at right vertex $v_0$, then swapping $c_1 \leftrightarrow c_2$ on the alternating $(c_1, c_2)$-component of $u_0$ yields a proper $k$-edge-coloring $\mathrm{col}'$ with the exact same edge support such that $c_2$ is missing at both $u_0$ and $v_0$ (\texttt{kempe\_swap\_frees\_color}).
\end{lemma}
\begin{proof}
If $c_1 = c_2$, take $\mathrm{col}' = \mathrm{col}$. Otherwise run the monotone fixed-point iteration \texttt{kempeIter col c\_1 c\_2 u\_0} starting from $(\{u_0\}, \emptyset)$: add $v$ to $S_R$ when some $u \in S_L$ has $\mathrm{col}(u, v) = c_2$, and add $u$ to $S_L$ when some $v \in S_R$ has $\mathrm{col}(u, v) = c_1$. At a fixed point $(S_L, S_R)$:
\begin{itemize}
\item Every $v \in S_R$ has a $c_2$-edge from some $u \in S_L$, and every $u \in S_L \setminus \{u_0\}$ has a $c_1$-edge to some $v \in S_R$.
\item Consequently, for every edge $(u, v)$ colored $c_1$ or $c_2$, properness and the fact that $c_1$ is missing at $u_0$ yield the exact closure equivalence $u \in S_L \iff v \in S_R$.
\item Since $c_2$ is missing at $v_0$, we have $v_0 \notin S_R$.
\end{itemize}
Define $\mathrm{col}'(u, v)$ by applying the involution \texttt{swapCol c\_1 c\_2} whenever $u \in S_L$, and leaving $\mathrm{col}(u, v)$ unchanged otherwise. Properness at every left vertex holds because \texttt{swapCol} is injective; properness at every right vertex follows from the closure equivalence $u \in S_L \iff v \in S_R$. At $u_0 \in S_L$, color $c_2$ could only arise from a $c_1$-edge under $\mathrm{col}$ (impossible); at $v_0 \notin S_R$, color $c_2$ could only arise from a $c_2$-edge under $\mathrm{col}$ (also impossible).
\end{proof}

\begin{theorem}[K\H{o}nig's Line-Coloring Theorem]
For every bipartite graph $G$ and every $k \in \mathbb{N}$:
\begin{enumerate}
\item If $G$ has maximum degree at most $\Delta$, then $G$ is properly $\Delta$-edge-colorable (\texttt{konig\_edge\_coloring\_exists}).
\item $G$ is properly $k$-edge-colorable if and only if $\Delta(G) \le k$ (\texttt{konig\_line\_coloring\_thm}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) proceeds by induction on the edge count \texttt{edgeCount G}. For zero edges, assign \texttt{none} everywhere. Otherwise delete one edge $e = (u_0, v_0)$ to form $G' = \mathrm{delEdge}\,G\,e$, properly $\Delta$-edge-color $G'$ by induction, choose colors $c_1$ missing at $u_0$ and $c_2$ missing at $v_0$ (since both degrees dropped strictly below $\Delta$), apply \texttt{kempe\_swap\_frees\_color} to free $c_2$ at both $u_0$ and $v_0$, and assign color $c_2$ to $e$. The forward direction of~(2) (\texttt{hasMaxDegLe\_of\_edgeColorable}) follows from injectivity of a proper coloring on incident edges at every vertex.
\end{proof}

\begin{corollary}[Regular Bipartite Decomposition]
Let $G = (\mathrm{Fin}\,m, \mathrm{Fin}\,n, \mathrm{adj})$ be a $d$-regular bipartite graph (\texttt{IsRegularBip G d}).
\begin{enumerate}
\item $G$ decomposes into $d$ pairwise edge-disjoint perfect matchings $M_0, \dots, M_{d-1}$, with each edge belonging to a unique $M_c$ (\texttt{regular\_bip\_perfect\_matching\_decomp}).
\item If $d \ge 1$, then $m = n$ (\texttt{regular\_bip\_eq\_sides}).
\end{enumerate}
\end{corollary}
\begin{proof}
Color $G$ with $d$ colors using \texttt{konig\_edge\_coloring\_exists}, and let $M_c$ be the color-$c$ edge class. At each vertex of degree $d$, the $d$ incident edges carry $d$ distinct colors in $\mathrm{Fin}\,d$, so by pigeonhole every color class meets every vertex and is therefore a perfect matching. When $d \ge 1$, the perfect matching $M_0$ induces a bijection between $\mathrm{Fin}\,m$ and $\mathrm{Fin}\,n$.
\end{proof}

\section{Verified Concrete Examples}

Using the complete bipartite family \texttt{Kmn m n} (whose maximum degree is proved to equal $\max(m, n)$ for $m, n > 0$ in \texttt{Kmn\_maxDegree}), Section~5 of \texttt{KonigMatching.lean} verifies:
\begin{itemize}
\item $C_4 \cong K_{2,2}$: properly $2$-edge-colorable (\texttt{C4\_line\_coloring}), with $\tau(K_{2,2}) = \nu(K_{2,2}) = 2$ (\texttt{C4\_matching\_cover\_eq}).
\item $K_{2,3}$: properly $3$-edge-colorable and not $2$-edge-colorable (\texttt{K23\_line\_coloring}), with $\nu(K_{2,3}) = \tau(K_{2,3}) = 2$ and $\alpha(K_{2,3}) = 3$ (\texttt{K23\_invariants}).
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{KonigMatching.lean} (2{,}934 lines, 133{,}996 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 31 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Weak duality $\nu \le \tau$ (simple) & \texttt{matching\_le\_vertexCover} & \texttt{propext, Classical.choice, Quot.sound} \\
Cover $\iff$ indep.\ complement & \texttt{isVertexCover\_iff\_compl\_isIndepSet} & \texttt{propext, Classical.choice, Quot.sound} \\
Indep.\ $\iff$ cover complement & \texttt{isIndepSet\_iff\_compl\_isVertexCover} & \texttt{propext, Classical.choice, Quot.sound} \\
Invariant weak duality & \texttt{matchingNum\_le\_vertexCoverNum} & \texttt{propext, Classical.choice, Quot.sound} \\
Gallai first identity $\alpha+\tau=n$ & \texttt{gallai\_first\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
Upper bound $\nu+\rho \le n$ & \texttt{matching\_add\_edgeCover\_upper} & \texttt{propext, Classical.choice, Quot.sound} \\
Star-cover matching lemma & \texttt{matching\_of\_minimal\_edgeCover} & \texttt{propext, Classical.choice, Quot.sound} \\
Lower bound $n \le \nu+\rho$ & \texttt{le\_matching\_add\_edgeCover} & \texttt{propext, Classical.choice, Quot.sound} \\
Gallai second identity $\nu+\rho=n$ & \texttt{gallai\_second\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
Bipartite weak duality & \texttt{bip\_weak\_duality} & \texttt{propext, Classical.choice, Quot.sound} \\
Alternating-chain pruning & \texttt{prune\_altChain} & \texttt{propext, Classical.choice, Quot.sound} \\
Berge augmentation & \texttt{augment\_of\_altWalkR} & \texttt{propext, Classical.choice, Quot.sound} \\
K\H{o}nig cover construction & \texttt{konig\_cover\_from\_maxMatching} & \texttt{propext, Classical.choice, Quot.sound} \\
K\H{o}nig--Egerv\'ary $\tau=\nu$ & \texttt{konig\_egervary\_thm} & \texttt{propext, Classical.choice, Quot.sound} \\
Embedding preserves $\nu$ & \texttt{bip\_simple\_matchingNum\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Embedding preserves $\tau$ & \texttt{bip\_simple\_vertexCoverNum\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
K\H{o}nig on \texttt{G.toGraph} & \texttt{bip\_konig\_simple} & \texttt{propext, Classical.choice, Quot.sound} \\
K\H{o}nig second identity $\alpha=\rho$ & \texttt{konig\_alpha\_eq\_rho} & \texttt{propext, Classical.choice, Quot.sound} \\
Hall's marriage theorem (iff) & \texttt{hall\_marriage\_thm} & \texttt{propext, Classical.choice, Quot.sound} \\
Missing left color & \texttt{exists\_missing\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
Missing right color & \texttt{exists\_missing\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
Two-color Kempe swap & \texttt{kempe\_swap\_frees\_color} & \texttt{propext, Classical.choice, Quot.sound} \\
$\Delta$-edge-coloring existence & \texttt{konig\_edge\_coloring\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
Colorable $\implies \Delta \le k$ & \texttt{hasMaxDegLe\_of\_edgeColorable} & \texttt{propext, Classical.choice, Quot.sound} \\
K\H{o}nig line coloring $\chi'=\Delta$ & \texttt{konig\_line\_coloring\_thm} & \texttt{propext, Classical.choice, Quot.sound} \\
Regular decomposition & \texttt{regular\_bip\_perfect\_matching\_decomp} & \texttt{propext, Classical.choice, Quot.sound} \\
Regular equal parts $m=n$ & \texttt{regular\_bip\_eq\_sides} & \texttt{propext, Classical.choice, Quot.sound} \\
$C_4$ line coloring & \texttt{C4\_line\_coloring} & \texttt{propext, Classical.choice, Quot.sound} \\
$C_4$ invariants ($\nu=\tau=2$) & \texttt{C4\_matching\_cover\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
$K_{2,3}$ line coloring ($\chi'=3$) & \texttt{K23\_line\_coloring} & \texttt{propext, Classical.choice, Quot.sound} \\
$K_{2,3}$ invariants & \texttt{K23\_invariants} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of \texttt{KonigMatching.lean} (namespace \texttt{KonigMatching}; 31 declarations, matching \texttt{anc/verification.log} verbatim).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}